\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdfauthor={Peter Graham},pdftitle={A vertex-transitive graph whose independent sets have an antichain larger than every layer}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\title{A vertex-transitive graph whose independent sets have an antichain larger than every layer}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 9, 2026\\[2pt] \small Zenodo archive: \url{https://doi.org/10.5281/zenodo.25059059}\\
\small \href{https://github.com/6/clank-lab/tree/vertex-transitive-sperner-v1/results/vertex-transitive-sperner/checks}{Computer checks}}
\begin{document}
\maketitle
\begin{abstract}
We construct a vertex-transitive graph on 16 vertices with an antichain
of 80 independent sets, that is, 80 independent sets no one of which
contains another, although at most 64 of its independent sets have any
one size. This disproves a conjecture of Falgas-Ravry that in every
vertex-transitive graph no antichain of independent sets is larger than
the largest family of independent sets of a single size, as Sperner's
theorem guarantees for graphs with no edges. The graph is built from the
three-dimensional cube: replace each cube vertex by two adjacent
vertices, and for each cube edge join both vertices at one end to both at
the other. It has 1, 16, 64, 64 and 32 independent sets of sizes 0 to 4
and none larger, and the antichain consists of all 64 independent triples
together with the 16 pairs lying over opposite corners of the cube. The
proof is a short count. Two independently written programs verify the
construction exhaustively. Falgas-Ravry's companion conjecture for paths,
which Falgas-Ravry proved up to a constant factor, and the case of cycles
remain open.

This work has not yet been reviewed by experts. The proofs, the certificate checkers, the figure, the text and a significance assessment were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}

Let $G$ be a finite simple graph on the vertex set $[n]=\{1,\dots,n\}$. A
set of vertices is \emph{independent} if it contains no edge of $G$.
Following Falgas-Ravry~\cite{fr}, write $Q(G)$ for the family of all
independent sets of $G$, the empty set included, ordered by inclusion;
$Q^{(r)}(G)$ for its $r$th layer, the independent sets of size $r$; and
$s(G)$ for the largest size of an antichain in $Q(G)$, a family of
independent sets none of which contains another. Each layer is an
antichain, so
\begin{equation}\label{eq:layer}
 s(G)\ \ge\ \max_{0\le r\le n}\bigl|Q^{(r)}(G)\bigr|.
\end{equation}
When $G$ has no edges, $Q(G)$ is the family of all subsets of $[n]$, and
Sperner's theorem~\cite{sperner} is the statement that equality holds
in~\eqref{eq:layer}. A graph is \emph{vertex-transitive} if for any two
vertices some automorphism maps the first to the second.
Falgas-Ravry~\cite[Conjecture~9]{fr} conjectured that equality holds
in~\eqref{eq:layer} for every vertex-transitive graph.

We show that this conjecture fails. Write $Q_3$ for the graph of the three-dimensional
cube: its vertex set is $\{0,1\}^3$, and $x$ is adjacent to $y$ when they
differ in exactly one coordinate.

\begin{theorem}\label{thm:main}
Let $G$ be the graph with vertex set $\{0,1\}^3\times\{0,1\}$ in which two
distinct vertices $(x,b)$ and $(y,c)$ are adjacent if and only if $x=y$ or
$x$ and $y$ are adjacent in $Q_3$. Then $G$ is vertex-transitive. The
numbers of independent sets of $G$ of sizes $0,1,2,3,4$ are
\[
 1,\ 16,\ 64,\ 64,\ 32,
\]
and $G$ has no independent set of size $5$ or more. Moreover $Q(G)$
contains an antichain of $80$ sets, so $s(G)\ge 80>64=\max_r|Q^{(r)}(G)|$
and $G$ is a counterexample to~\cite[Conjecture~9]{fr}.
\end{theorem}

The graph $G$ is the lexicographic product $Q_3[K_2]$: each cube vertex
$x$ becomes two adjacent \emph{twins} $(x,0)$ and $(x,1)$, and twins over
adjacent cube vertices are joined by all four possible edges
(Figure~\ref{fig:graph}). The graph is connected and $7$-regular.

\paragraph{The idea.} Write $I(H,x)=\sum_r i_r(H)x^r$ for the
independence polynomial of a graph $H$, where $i_r(H)$ is the number of
independent sets of $H$ of size $r$. An independent set of $H[K_2]$ of
size $r$ is an independent set of $H$ of size $r$ together with a choice
of one of the two twins over each of its vertices, so $i_r(H[K_2])=2^r
i_r(H)$, that is, $I(H[K_2],x)=I(H,2x)$. This is the case $K=K_2$ of the
product formula $I(H[K],x)=I(H,I(K,x)-1)$ of Brown, Hickman and
Nowakowski~\cite[Theorem~1.1]{bhn}; Brown and Hoshino use its clique case
$I(H[K_m],x)=I(H,mx)$ in the proof of~\cite[Theorem~2.3]{bh}.
Lemma~\ref{lem:lift} below includes the short direct proof. The cube has
$1,8,16,8,2$ independent sets of sizes $0$ to $4$, so after doubling
there are $64$ independent pairs and $64$ independent triples. Two
opposite corners of the cube form an independent pair that cannot be
extended. Choosing one twin at each corner gives four pairs in the
doubled cube, none of them contained in an independent triple, so all
$16$ such pairs can be added to the $64$ triples to form an antichain. In
the cube itself the same idea gives only $8+4=12$ sets, fewer than the
$16$ pairs; doubling brings the triples level with the pairs, so the
maximal pairs are added to a layer that is already largest. Our step is
this choice of the cube together with the lifted antipodal pairs. The
whole proof is elementary; Section~\ref{sec:verification} describes the
exact computation that checks each assertion of Theorem~\ref{thm:main}.

\paragraph{Prior work.} Falgas-Ravry asked for the width $s(G)$ of $Q(G)$
for a general graph~$G$~\cite[Problem~6]{fr} and conjectured equality
in~\eqref{eq:layer} for every vertex-transitive graph~\cite[Conjecture~9]{fr}.
The same section conjectures equality for paths~\cite[Conjecture~10]{fr}
and notes that equality can fail for other graphs. For example, in the
star $K_{1,4}$ the six pairs of leaves form the largest layer, and adding
the center as a singleton gives an antichain of seven sets; complete
multipartite graphs~\cite[Example~7]{fr} have $s(G)$ much larger than
every layer. The question for paths goes back to Cohen, Fachini and
K\"orner, who bounded $s(P_n)$ and asked for ``the maximum cardinality of
a Sperner family'' of $0$--$1$ strings with no two consecutive
ones~\cite[Section~4]{cfk}. Falgas-Ravry proved that there is a constant
$C>1$ with $s(P_n)\le C\max_r|Q^{(r)}(P_n)|$~\cite[Theorem~11]{fr}, and
proved the conjecture for paths with $n<11$~\cite[Section~4]{fr}.
Wagner~\cite[Section~2.2]{wagner} verified the conjecture for paths with
$n\le24$ by integer programming, recalled the vertex-transitive
conjecture, and observed that the same integer-programming formulation
can be set up to test any given graph. Falgas-Ravry's contribution to the
problem collection of the 2014 Mittag-Leffler
program~\cite[Section~4.4]{iml} asks for conditions sufficient for
equality or near equality in~\eqref{eq:layer} (Question~4.7) and
conjectures equality for cycles and for paths (Conjecture~4.8).
Theorem~\ref{thm:main} settles the vertex-transitive conjecture in the
negative and does not bear on the conjectures for paths and cycles.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.55,
  twin/.style={circle,fill=black,inner sep=1.4pt},
  blob/.style={draw,rounded corners=5pt,minimum width=0.72cm,minimum height=0.36cm}]
  \foreach \name/\x/\y/\pos in {000/0/0/below left, 100/2/0/below right,
      010/0.9/0.75/above right, 110/2.9/0.75/right, 001/0/2/left,
      101/2/2/below right, 011/0.9/2.75/above left, 111/2.9/2.75/above right} {
    \node[blob,fill=white,label={[font=\scriptsize,inner sep=1pt]\pos:$\name$}] (\name) at (\x,\y) {};
    \node[twin] at (\x-0.11,\y) {};
    \node[twin] at (\x+0.11,\y) {};
  }
  \foreach \a/\b in {000/100, 000/010, 000/001, 100/110, 100/101, 010/110,
      010/011, 001/101, 001/011, 110/111, 101/111, 011/111} {
    \draw[thick] (\a) -- (\b);
  }
\end{tikzpicture}
\caption{The graph $G=Q_3[K_2]$. Each box holds the twins $(x,0)$ and
$(x,1)$ over the cube vertex $x$, which are adjacent; a line between two
boxes stands for the edges joining each twin in one box to each twin in
the other. The pairs used in the
antichain lie over opposite corners, such as $000$ and $111$.}
\label{fig:graph}
\end{figure}

\section{Proof of Theorem~\ref{thm:main}}

Write $\bar x$ for the antipode of $x\in\{0,1\}^3$, obtained by changing
all three coordinates, and $|x|$ for the number of coordinates of $x$
equal to $1$. Cube vertices with $|x|$ even form one class of the
bipartition of $Q_3$, those with $|x|$ odd the other, and $x$ and $\bar x$
lie in different classes.

\begin{lemma}\label{lem:transitive}
$G$ is vertex-transitive.
\end{lemma}

\begin{proof}
For $a\in\{0,1\}^3$ and $t\in\{0,1\}$ let
$\tau_{a,t}(x,b)=(x+a,\,b+t)$, with addition modulo $2$ in each
coordinate. Since $x+a$ and $y+a$ differ in the same coordinates as $x$
and $y$, the map $\tau_{a,t}$ preserves both conditions ``$x=y$'' and
``$x$ adjacent to $y$ in $Q_3$'', so it is an automorphism of $G$. Given
vertices $(x,b)$ and $(y,c)$, the automorphism $\tau_{x+y,\,b+c}$ maps the
first to the second.
\end{proof}

\begin{lemma}\label{lem:cube}
The numbers of independent sets of $Q_3$ of sizes $0,1,2,3,4$ are
$1,8,16,8,2$, and there are none larger. An independent set of $Q_3$ that
meets both classes of the bipartition is an antipodal pair
$\{x,\bar x\}$, and every antipodal pair is a maximal independent set.
\end{lemma}

\begin{proof}
A vertex $x$ is adjacent to every vertex $z$ of the other class except
$\bar x$: such a $z$ differs from $x$ in an odd number of coordinates, so
in exactly one coordinate unless $z=\bar x$. In an independent set
meeting both classes, each vertex must therefore be the antipode of every
vertex from the other class. Two distinct vertices of one class have
different antipodes, so each class contributes exactly one vertex, and
the set consists of two opposite corners $\{x,\bar x\}$. The same fact
shows that every vertex outside $\{x,\bar x\}$ is adjacent to $x$ or to
$\bar x$, so antipodal pairs are maximal. Each class has $4$ vertices and
no internal edges. For $r\ge1$, each class contributes $\binom4r$
independent sets of size $r$ lying inside it; the two contributions are
disjoint, and there are $4$ additional antipodal pairs. This gives $1$,
$8$, $12+4$, $8$ and $2$ independent sets of sizes $0$ to $4$, and none
of size $5$ or more.
\end{proof}

\begin{lemma}\label{lem:lift}
Let $\pi(x,b)=x$. A set $S$ of vertices of $G$ is independent if and only
if $\pi$ is injective on $S$ and $\pi(S)$ is independent in $Q_3$.
Consequently $G$ has $2^r i_r$ independent sets of size $r$, where $i_r$
is the number of independent sets of $Q_3$ of size $r$.
\end{lemma}

\begin{proof}
Two distinct vertices of $G$ are adjacent exactly when their images under
$\pi$ are equal or adjacent in $Q_3$, which gives the first statement. An
independent set of $G$ of size $r$ is therefore determined by an
independent set $T$ of $Q_3$ of size $r$ and a choice of one of the two
twins over each vertex of $T$, and there are $2^r$ such choices.
This is the case $K=K_2$ of~\cite[Theorem~1.1]{bhn}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:transitive} gives vertex-transitivity. By
Lemmas~\ref{lem:cube} and~\ref{lem:lift}, the layers of $Q(G)$ have sizes
$1$, $2\cdot8=16$, $4\cdot16=64$, $8\cdot8=64$ and $16\cdot2=32$, and all
higher layers are empty. Let $\mathcal P$ be the family of the $16$ sets
$\{(x,b),(\bar x,c)\}$ with $x\in\{0,1\}^3$ and $b,c\in\{0,1\}$; each
unordered pair $\{x,\bar x\}$ contributes $4$ sets. They are independent by
Lemma~\ref{lem:lift}. They are also maximal: any further vertex $(z,d)$
either has $z\in\{x,\bar x\}$, and is then the twin of one of the two, or
has $z$ adjacent to $x$ or to $\bar x$ by Lemma~\ref{lem:cube}; either
way it is adjacent to a vertex of the pair. Let
$\mathcal A=Q^{(3)}(G)\cup\mathcal P$. Two distinct sets of the same size
are incomparable, a triple is not contained in a pair, and a set of
$\mathcal P$ is not contained in any independent triple because it is
maximal. So $\mathcal A$ is an antichain, of size $64+16=80$.
\end{proof}

We have not determined $s(G)$, nor the smallest order of a counterexample to
\cite[Conjecture~9]{fr}.

\section{Computational verification}\label{sec:verification}

The accompanying files give an exact certificate for
Theorem~\ref{thm:main} and two programs that check it from the
definitions. In the certificate the vertex $(x,b)$ is numbered
$2(4x_1+2x_2+x_3)+b$, from $0$ to $15$, and a set $S$ of vertices is
recorded as the integer $\sum_{v\in S}2^v$. The certificate lists the $56$
edges; for each size $r$ from $0$ to $16$, the sorted list of the
encodings of all independent sets of size $r$; the encodings of the $80$
sets of the antichain; and the $16$ permutations $\tau_{a,t}$ of
Lemma~\ref{lem:transitive}.

Each program recomputes adjacency from the definition in
Theorem~\ref{thm:main}, enumerates all $2^{16}=65{,}536$ vertex subsets,
and requires the certificate's lists of independent sets to equal the
ones it computes, so every count in Theorem~\ref{thm:main} is checked by
exhaustion, without Lemma~\ref{lem:lift} or any symmetry reduction. Each
then checks that the $80$ listed sets are independent and pairwise
incomparable and that $80$ exceeds every layer, and checks separately
that the $16$ permutations are automorphisms of $G$ that together map
every vertex to every vertex. The two programs were written
independently. Both accept the certificate, and both reject four
deliberately altered certificates for the intended reasons. The
accompanying \texttt{checks/README.md} gives the reproduction command,
the altered cases and their expected failure reasons; the check uses only
the Python standard library and runs in about a second. Correctness of
the check relies on the Python implementations and on the interpretation
of the certificate described here.


\begin{thebibliography}{9}

\bibitem{bhn} J. I. Brown, C. A. Hickman and R. J. Nowakowski, \emph{The
independence fractal of a graph}, Journal of Combinatorial Theory,
Series~B \textbf{87} (2003), no.~2, 209--230.
\href{https://doi.org/10.1016/S0095-8956(02)00014-X}{doi:10.1016/S0095-8956(02)00014-X}.

\bibitem{bh} J. Brown and R. Hoshino, \emph{Independence polynomials of
circulants with an application to music}, Discrete Mathematics
\textbf{309} (2009), no.~8, 2292--2304.
\href{https://doi.org/10.1016/j.disc.2008.05.003}{doi:10.1016/j.disc.2008.05.003}.

\bibitem{cfk} G. Cohen, E. Fachini and J. K\"orner, \emph{Skewincidence},
IEEE Transactions on Information Theory \textbf{57} (2011), no.~11,
7313--7316. \href{https://doi.org/10.1109/TIT.2011.2161753}{doi:10.1109/TIT.2011.2161753};
Section numbers and the quotation refer to
\href{https://arxiv.org/abs/1003.3986v1}{arXiv:1003.3986v1}.

\bibitem{fr} V. Falgas-Ravry, \emph{Sperner's problem for
$G$-independent families}, Combinatorics, Probability and Computing
\textbf{24} (2015), no.~3, 528--550.
\href{https://doi.org/10.1017/S0963548314000558}{doi:10.1017/S0963548314000558}.
Statement and section numbers refer to
\href{https://arxiv.org/abs/1302.6039v2}{arXiv:1302.6039v2} (October 7, 2013).

\bibitem{iml} K. Markstr\"om, \emph{Problem collection from the IML
programme: Graphs, Hypergraphs, and Computing},
\href{https://arxiv.org/abs/1511.00270v1}{arXiv:1511.00270v1} (2015),
Section~4.4 (V. Falgas-Ravry).

\bibitem{sperner} E. Sperner, \emph{Ein Satz \"uber Untermengen einer
endlichen Menge}, Mathematische Zeitschrift \textbf{27} (1928), 544--548.
\href{https://doi.org/10.1007/BF01171114}{doi:10.1007/BF01171114}.

\bibitem{wagner} A. Z. Wagner, \emph{Refuting conjectures in extremal
combinatorics via linear programming}, Journal of Combinatorial Theory,
Series A \textbf{169} (2020), 105130.
\href{https://doi.org/10.1016/j.jcta.2019.105130}{doi:10.1016/j.jcta.2019.105130}.
Section numbers refer to
\href{https://arxiv.org/abs/1903.05495v1}{arXiv:1903.05495v1}.

\end{thebibliography}
\end{document}